\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.03in,top=.95in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Perfectly Smooth Three-Query Decoding over the Integers},
 pdfauthor={Guy Zyskind},pdfsubject={Locally decodable codes and private information retrieval}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\src}{https://github.com/guyz/papers/tree/main/2026/mpc/integer-pir}
\numberwithin{equation}{section}
\title{\bfseries\fontsize{17}{21}\selectfont Perfectly Smooth Three-Query Decoding\\over the Integers}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1em}\setlength{\rightmargin}{1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Can three servers retrieve a record privately by adding and subtracting elements
of an arbitrary abelian group, with one group element per reply and the same
short queries for every group? We construct such a protocol. For $n$ records
each query has $2^{O(\sqrt{\log n\log\log n})}$ bits.
The three coefficient vectors sum over the integers to the requested unit
vector times a sign known to the client. Every coefficient has absolute value
at most two.

Su constructed a zero-one matrix of length $L$ with $L/8$ disjoint signed
recovery triples per coordinate at the same asymptotic scale. We allow
signed entries and partition \emph{all} positions into recovery triples for
each coordinate. Every individual read is uniform and decoding succeeds with
probability at least $1-3\delta$ after a $\delta$ fraction of corruptions.
The construction uses an eight-state table and two binary masks. A ternary
mask selects which binary mask recovers the record. The other contributes
zero to the sum of the replies. For each target, each query map permutes the full
seed space.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
I asked for practical applications of recent results in coding theory to
private information retrieval. I chose to pursue the three-server construction
and asked for comparisons with existing protocols, including the cost of
retrieving large records. I also asked for a separate study of prior work
before publication.

GPT-6 working in Codex identified Su's recovery triples as a starting point,
derived the eight-state table and proposed selecting between two masks to
obtain one reply per server. It developed the proofs, wrote the manuscript
and implemented the comparisons. It formalized the finite construction,
privacy and recovery arguments in Lean. Appendix~\ref{app:formal} specifies
the scope of these checks.
\clearpage
\pagenumbering{arabic}
\section{Introduction}

A client wants record $M_j$ from three replicas of $M\in G^n$.
Each server can add and negate elements of the abelian group $G$.
Can the client send a short query to each replica, receive one element
of $G$ from each, and recover $M_j$ exactly, while each individual query
hides $j$? We require a single protocol whose queries and integer coefficients
are independent of $G$. In particular the protocol must work for $\Z$.
This requirement is useful when a group is presented only through its
operations, or when the same queries will be evaluated on several groups.

Su~\cite[Theorem 1 and Section 6]{su} gives an integer identity for
three-query local decoding over every abelian group. For each message
coordinate there are $L/8$ disjoint recovery triples in a code of length
$L$, where $\log\log L=O(\sqrt{\log n\log\log n})$. The decoder chooses
from states that pass a test at the target. A server observing a single
position needs a distribution independent of the target. Indeed, a fixed
signed sum giving the positive unit vector for every seed is incompatible
with that privacy requirement over $\Z$ (Lemma~\ref{l:sign}).

\begin{theorem}\label{thm:main}
For every $n\ge 2$ there are a finite set $S$, three maps
$A_t:S\to\{-2,-1,0,1,2\}^n$ and, for each $j\in[n]$, permutations
$Q_{t,j}$ of $S$ and a function $\epsilon_j:S\to\{-1,1\}$ such that
\begin{equation}\label{eq:main}
  \sum_{t=0}^2 A_t(Q_{t,j}(s))=\epsilon_j(s)e_j
  \quad\text{in }\Z^n\quad\text{for every }s\in S.
\end{equation}
Here $\log_2|S|=2^{O(\sqrt{\log n\log\log n})}$. Each query can be
generated and each individual coefficient evaluated in $n^{o(1)}$
bit operations, with expected time for exact random sampling.
\end{theorem}

Sample $s$ uniformly. Send $Q_{t,j}(s)$ to server $t$, which returns
$\sum_i A_t(Q_{t,j}(s))_i M_i$. Equation~\eqref{eq:main} gives recovery
by adding the replies and applying $\epsilon_j(s)$. Every single query is
uniform on $S$. This is one-round information-theoretic PIR
\cite{cgks} with three group elements of download. The client need not
know a modulus or divide in $G$. We assume honest answers, fresh
independent seeds and privacy against one server. We count group elements
separately from bits since an element of $G$ need not have a bounded
representation.

\begin{proposition}\label{p:ldc}
For every abelian group the same integer matrix gives an additive code of
length $L=3|S|$ and relative distance at least $1/3$. Its nonadaptive
three-query decoder has uniform individual reads, perfect completeness
and failure probability at most $3\delta$ under a fraction $\delta$ of
symbol errors.
\end{proposition}
\begin{proof}
Index the columns by $(t,q)$ and take column $A_t(q)$. For fixed $j$ the
triples $\{(t,Q_{t,j}(s)):0\le t\le 2\}$ partition the columns since
each $Q_{t,j}$ is a permutation. Two messages differing at $j$ must
differ somewhere in each triple after encoding. A corrupted position
spoils at most one seed. Sample a uniform seed and read the three positions
in a uniformly random order. Each read is uniform on all $L$ positions.
The decoder uses the same sign as the PIR client.
\end{proof}

\subsection{What the sign permits}

\begin{lemma}\label{l:sign}
Suppose that for $n\ge2$ the marginal distribution of each server's query
is independent of $j$ and its integer coefficient vector has finite
expectation. If the sum of the vectors is $\epsilon_j e_j$ almost surely,
then $\E\epsilon_j=0$ for every $j$. In particular, a multiplier in
$\{-1,1\}$ must be balanced.
\end{lemma}
\begin{proof}
By linearity of expectation the expected sum is independent of $j$. Its
$j$th coordinate is zero when the target is any $k\ne j$. For target $j$
that coordinate equals $\E\epsilon_j$.
\end{proof}

The fixed signs of Su's recovery formula can be incorporated into the
three server maps. The resulting multiplier is always $+1$, so the lemma
rules out simply resampling those oriented triples to get private queries.
Our multiplier depends on the seed. It is harmless for retrieval but
does not give three additive shares of a prescribed point function over
the integers.

\subsection{Prior work}

The conversion from perfectly smooth local decoding to PIR is standard
\cite[Lemma 6.2]{yek}. Perfect smoothness means that each read is
uniform on the code positions, even when the requested coordinate is
fixed. Disjoint triples alone give an upper bound on the mass of any one
position. Our contribution is to achieve the partition in
Proposition~\ref{p:ldc} with a bounded integer identity, starting from
Su's two controls and binary permutations.

The distinction between fixed and arbitrary groups affects the best
comparison. Li~\cite[Theorems 1.1 and 1.2]{li} constructs perfectly private
distributed point functions on $2t+1$ servers against $t$ collusions for
every finite abelian output group. For records in a group of known finite
exponent $m$, take $t=1$, output group $\Z/m\Z$ and point value one.
Each server weights the records by integer representatives of its share
vector and adds. The client adds the three replies. Multiples of $m$
act as zero. For fixed $m$, the key bound
$2^{O_m((\log\log n)^2)}$ is asymptotically smaller than ours and the
reconstruction needs no sign. This comparison applies to a long vector
of counters with the same modulus, regardless of the vector length.
The modular identity alone does not ensure cancellation over $\Z$.

Ball, Podolskii and Prior~\cite[Corollary 23]{bpp} obtain one linear
answer per server with $2^{O((\log\log n)^2)}$ query bits over a selected
prime field. Bhattacharyya~\cite{bha} attains this scale for perfectly
smooth binary linear decoding with XOR reconstruction. Wang~\cite{wang}
gives two-server arithmetic PIR over all finite fields, measuring
communication in field elements and allowing longer answers.
For arbitrary abelian groups, Stade~\cite{stade} proves the stronger
local \emph{correction} property at length $(5n)^n$. Our decoder recovers
message symbols. Throughout, logarithms are to base two unless indicated.

\section{A table and a choice between two masks}\label{s:table}

The proof uses two tests of a record index $i$ against a target $j$.
Write $a=a_j(i)$ and $b=b_j(i)$ for their bit values. The only index
passing both tests, meaning $a=b=0$, is $i=j$. The first test controls
a permutation of eight states. The second controls addition in $\F_3$.
We first construct the local rule. Section~\ref{s:short} gives short
descriptions of masks closed under that rule.

\subsection{The local identity}

Let $X_0=\{0,\ldots,7\}$. The permutations $\pi_t$ of $X_0$ are given
by their lists of images, with $\pi_0$ the identity and
\[
 \pi_1=(6,7,4,5,2,0,3,1),\qquad
 \pi_2=(1,0,3,2,6,4,7,5).
\]
For $x\in X_0$ and $y\in\F_3$ let $C_t(x,y)$ be entry $y$ of the
indicated triple, starting with entry zero.
\begin{center}
\begin{tabular}{cccc}
\toprule
$x$ & $C_0(x,\cdot)$ & $C_1(x,\cdot)$ & $C_2(x,\cdot)$\\
\midrule
0 & $(1,1,0)$ & $(0,-1,-1)$ & $(0,0,0)$\\
1 & $(0,0,0)$ & $(0,0,1)$ & $(-1,0,0)$\\
2 & $(0,0,0)$ & $(1,1,0)$ & $(0,-1,-1)$\\
3 & $(0,0,1)$ & $(-1,0,0)$ & $(0,0,0)$\\
4 & $(-1,0,0)$ & $(0,0,0)$ & $(0,0,1)$\\
5 & $(0,1,0)$ & $(0,1,0)$ & $(-1,0,-1)$\\
6 & $(1,0,1)$ & $(0,-1,0)$ & $(0,-1,0)$\\
7 & $(1,0,0)$ & $(0,0,0)$ & $(0,0,-1)$\\
\bottomrule
\end{tabular}
\end{center}
Write $D(x,y)=\sum_{t=0}^2 C_t(x,y)$. The table has the two properties
\begin{align}
 \sum_{t=0}^2 C_t(\pi_t^a x,y+tb)
   &=\begin{cases} D(x,y)&a=b=0,\\0&\text{otherwise},\end{cases}
       \label{eq:cancel}\\
 D(x,0),\,D(x,2)&\in\{-1,1\}.\label{eq:units}
\end{align}
These follow by substitution for the $8\cdot3\cdot4$ choices of
$(x,y,a,b)$. For example, for $x=5$ the three values of $D$ are
$(-1,2,-1)$. A target multiplier of two would lose information in a
group with elements of order two. More generally, summing
\eqref{eq:cancel} for $(a,b)=(0,1)$ over $y$ gives
$\sum_y D(x,y)=0$. Three signs cannot have this sum.

To obtain the permutations, number the eight sibling pairs in Su's
sixteen-leaf tree from zero. Take the pair of labels
$\{4h+w,4h+2+(v\mathbin{\mathrm{xor}}w)\}$ for bits $h,v,w$ and number
it $4h+2w+(v\mathbin{\mathrm{xor}}w)$. Su's inverse permutations
\cite[Section 2]{su} act on these eight sets by $\pi_t$. For these
permutations the nontarget identities in \eqref{eq:cancel} are linear
equations in the 72 entries. The displayed solution also gives the two
unit columns of \eqref{eq:units}. Only the identities and the action
verified below are needed for the proof.

\subsection{Making every seed usable}

Let $X,Y$ be finite spaces of descriptions of functions
$x:[n]\to X_0$ and $y:[n]\to\F_3$. Different descriptions may specify
the same function. Assume there are permutations $U_{t,j},V_t$ of $X$
and $L_{t,j}$ of $Y$ whose evaluations satisfy
\begin{align*}
 (U_{t,j}x)(i)&=\pi_t^{a_j(i)}x(i),&
 (V_tx)(i)&=\pi_t x(i),&
 (L_{t,j}y)(i)&=y(i)+tb_j(i).
\end{align*}
Using $V_t$ forces the first test to be nonzero everywhere. By
\eqref{eq:cancel} the resulting contribution will vanish even at $j$.

Take $S=X\times X\times Y$. Draw $s=(x,x',y)$ uniformly. The client
can tell from $y(j)$ whether the first copy is guaranteed to give a
unit. If it is not, the second copy will use $y(j)+1=2$. Send
\begin{equation}\label{eq:perm}
 Q_{t,j}(s)=
 \begin{cases}
 (U_{t,j}x,V_tx',L_{t,j}y)&y(j)\ne1,\\
 (V_tx,U_{t,j}x',L_{t,j}y)&y(j)=1.
 \end{cases}
\end{equation}
For a received triple $(z,z',u)$ server $t$ uses the vector
\begin{equation}\label{eq:server}
 A_t(z,z',u)_i=C_t(z(i),u(i))-C_t(z'(i),u(i)+1).
\end{equation}
Both terms are combined before the server replies.

\begin{lemma}\label{l:two}
The queries in \eqref{eq:perm} are permutations of $S$. The vectors
in \eqref{eq:server} satisfy \eqref{eq:main} with
\[
 \epsilon_j(s)=
 \begin{cases}
 D(x(j),y(j))&y(j)\ne1,\\
 -D(x'(j),2)&y(j)=1 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Fix $t,j$. Invert $L_{t,j}$ on the last component. This recovers $y$
and hence determines which of the two lines in \eqref{eq:perm} was
used. Invert the two specified binary permutations. Thus every query
has a unique preimage, including when descriptions are redundant.

For the copy receiving $V_t$, equation~\eqref{eq:cancel} with $a=1$
gives zero in every coordinate. For the other copy a test is nonzero
at every $i\ne j$. In both cases adding one to the ternary input
commutes with the shift by $tb_j(i)$. Only the active copy at $j$
remains, with the stated sign by \eqref{eq:units}. Each coefficient is
a difference of two members of $\{-1,0,1\}$.
\end{proof}
\section{Short queries}\label{s:short}

Suppose the tests $a_j$ lie in the binary span of $p$ functions
$f_1,\ldots,f_p$ on $[n]$, including the constant one. Suppose the
$b_j$ lie in the ternary span of $q$ functions $g_1,\ldots,g_q$ and
take values in $\{0,1\}$. Fix coefficient vectors for the constant
one and all tests. We use the same two-test hypothesis as
Su~\cite[Proposition 3]{su}.

\begin{proposition}\label{p:short}
Under these hypotheses and the joint zero condition, the construction
uses
\[
 |S|=2^{4p+2p^3}3^q,\qquad
 \lceil\log |S|\rceil=4p+2p^3+\lceil q\log 3\rceil.
\]
\end{proposition}
\begin{proof}
An element of $X$ consists of two binary coefficient vectors of length
$p$ and a binary array of length $p^3$. The vectors give functions $h,v$
in the span of the first list. The array gives a function $w$ in the
span of all ordered products $f_r f_s f_u$. At each index encode the
three bits as
\[
 x=4h+2w+(v\mathbin{\mathrm{xor}}w).
\]
Writing $a$ for a binary control function, the transformations below
use arithmetic in $\F_2$.
\begin{center}
\begin{tabular}{c c c c}
\toprule
$t$ & first bit & second bit & third bit\\
\midrule
0 & $h$ & $v$ & $w$\\
1 & $h+a$ & $v+a$ & $w+a(1+hv)$\\
2 & $h$ & $v+a$ & $w+ah(1+v)$\\
\bottomrule
\end{tabular}
\end{center}
For $a=0$ each map fixes the state. Substitution of the eight inputs
at $a=1$ gives the lists of images of $\pi_t$.
Use $a=a_j$ for $U_{t,j}$ and $a=1$ for $V_t$.

These maps act on descriptions. Write $c,A,H,V$ for the coefficient
vectors of $1,a,h,v$. To the third array add
$A\otimes c\otimes c+A\otimes H\otimes V$ at server one and
$A\otimes H\otimes c+A\otimes H\otimes V$ at server two.
Evaluation of a pure tensor gives the pointwise product of the
corresponding functions, by distributivity. Inverting the translations
of the first two vectors recovers $H,V$, so the change to the array
can be undone. No independence of the generators is needed.

An element of $Y$ is a ternary coefficient vector of length $q$.
Adding $t$ times the vector for $b_j$ implements $L_{t,j}$ and is
invertible. We have $|X|=2^{2p+p^3}$ and $|Y|=3^q$. Now apply
Lemma~\ref{l:two} to $X\times X\times Y$.
\end{proof}

\subsection{The two tests and their cost}

We include the parameter argument to track the cost of the cubic
array. Following Su~\cite[Proposition 5]{su}, choose powers
$A_2=2^u$, $A_3=3^v$ and label the records by distinct $h$-subsets
$J_i$ of $[d]$, with $h=A_2A_3-1$. For $\lambda=2,3$ put
\begin{equation}\label{eq:bin}
 c_{\lambda,j}(i)=1-\binom{|J_i\cap J_j|}{A_\lambda-1}
 \quad\text{in }\F_\lambda.
\end{equation}
Take $a_j=c_{2,j}$ and $b_j=c_{3,j}$. Indeed, write
$z=|J_i\cap J_j|=sA_\lambda+r$ with $0\le r<A_\lambda$.
In $\F_\lambda[T]$ we have
$(1+T)^z=(1+T^{A_\lambda})^s(1+T)^r$. The coefficient of
$T^{A_\lambda-1}$ is one if $r=A_\lambda-1$ and zero otherwise.
Thus the tests are bit-valued and both vanish precisely when
$A_2A_3$ divides $z+1$. Since $1\le z+1\le A_2A_3$, this is
equivalent to $J_i=J_j$.

The binomial coefficient counts subsets of $J_j$ of the prescribed
size contained in $J_i$. Include the constant and all functions
$i\mapsto\ind\{R\subseteq J_i\}$ for $|R|=A_\lambda-1$. This gives
\[
 p=1+\binom d{A_2-1},\qquad q=1+\binom d{A_3-1}.
\]
The coefficient of each such function in~\eqref{eq:bin} is $-1$ if
$R\subseteq J_j$ and zero otherwise.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose the least integer $r\ge1$ with $r\,4^r\ge\log n$.
Set $s=2^r$, $A_2=s$, $A_3=3^{\lceil\log_3 s\rceil}$ and $d=s^8$.
Then $s^2-1\le h<3s^2$ and $d/h\ge s^2$. Thus
\[
 \binom dh\ge(d/h)^h\ge s^{2h}\ge s^{s^2}\ge n.
\]
Both list sizes are at most $1+d^{3s}$. For $r\ge2$, minimality
gives $r4^r<8\log n$ and $r=O(\log\log n)$. Consequently
$rs=O(\sqrt{\log n\log\log n})$, and Proposition~\ref{p:short}
gives the stated bit bound. Bounded $n$ is covered directly by the
same construction.

Use the first $n$ labels in lexicographic order. A label can be
recovered from its index by scanning $[d]$ and counting completions
of each possible prefix with binomial coefficients. Here $d$ and the
bit lengths of the counts are polynomial in $\log(n+1)$. Listing the
tests for a target or the generator values at an index, then forming
or evaluating the two arrays, takes
$O((p^3+q)\operatorname{polylog}(n+1))$ elementary operations.
One may transmit the ternary vector in binary by mixed-radix conversion
in time polynomial in $q$, still $n^{o(1)}$. Independent uniform trits
can be sampled by rejecting one of the four outcomes of two fair bits.
This bounds expected randomness and time, without a worst-case bound
on the number of fair bits. The query length is fixed. A server can
scan all $n$ records in $n^{1+o(1)}$ bit operations on the coefficients
and $O(n)$ group operations, without database preprocessing.
\end{proof}

\section{A rectangular implementation}\label{s:grid}

The asymptotic construction can require very large arrays. A direct
variant gives a simpler comparison at finite sizes. Pad the database
with zeroes to $m$ rows and $k$ columns. Use inequality with the
requested row for $a_j$ and inequality with the requested column for
$b_j$. Each binary mask assigns one independent state to each row.
The ternary mask assigns one trit to each column. All maps in
Lemma~\ref{l:two} are now coordinatewise permutations. With five trits
per byte the upload to one server is
\[
 \lceil 6m/8\rceil+\lceil k/5\rceil\quad\text{bytes}.
\]
The client needs $O(m+k)$ work plus a constant number of operations on
records. Each replica can evaluate both terms in one scan with a constant
number of group operations per record. Choosing $m,k$ of order
$\sqrt n$ gives square-root upload.

\pa{Cost of returning just one element}
A simpler use of the table sends one binary mask and one ternary mask
transformed by $U_{t,j},L_{t,j}$. Server $t$ returns the two sums
with coefficients $C_t(x,y)$ and $-C_t(x,y+1)$ separately, where $x,y$
denote the received values at a record. The client uses the first sum
if the original $y(j)\ne1$ and the second otherwise. This follows from
\eqref{eq:cancel}--\eqref{eq:units}. Replacing 6 by 3 in the upload
formula gives its cost. At $n=2^{20}$, minimizing each packed length
gives aggregate uploads of 2,382 and 1,683 bytes respectively. The
additional 699 bytes buy a saving of three records. The costs coincide
at 233 bytes per record.

\pa{Local comparison}
For $2^{20}$ records of 4 KiB, the following measurements use replicas
of a 4 GiB array on one Apple M5 Max. Each record consists of 512
coordinates in $\Z/2^{64}\Z$. Communication totals cover the requests
and replies of all servers. Times in milliseconds are medians of five trials after a warmup.
The client time includes query generation and recovery. Server times
are summed over sequential replicas. Framing and transport are excluded. The code and raw results accompany
the paper. All methods used the original array without an auxiliary
index.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Method & Upload (B) & Download (B) & Total (B) & Client & Servers\\
\midrule
Three servers, one sum each & 2,382 & 12,288 & 14,670 & 0.029 & 149.3\\
Three servers, two sums each & 1,683 & 24,576 & 26,259 & 0.024 & 147.9\\
Two servers, blocked subsets & 43,692 & 49,152 & 92,844 & 0.011 & 89.6\\
Four servers, mixed difference & 1,024 & 16,384 & 17,408 & 0.006 & 116.4\\
Three servers, quadratic ring & 69,552 & 12,288 & 81,840 & 0.015 & 269.7\\
Three servers, binary XOR & 1,089 & 12,288 & 13,377 & 0.006 & 124.9\\
\bottomrule
\end{tabular}
\end{center}

The two-server comparison toggles the target block in a uniform
subset mask and subtracts the two sums, with a sign correction.
The block length minimizing traffic here is six records. The four-server
comparison toggles a row and a column in independent bit masks and
uses the mixed difference of the four resulting rectangle sums.
Both comparisons apply over arbitrary abelian groups.

For the last two comparisons, label records by distinct pairs of
different indices among 1,449 variables. Let $v$ indicate the requested
pair and let $r$ be a uniform vector in the quadratic extension
$R[\omega]/(\omega^2+\omega+1)$ of $R=\Z/2^{64}\Z$ or $\F_2$.
Send $r+tv$ for $t=1,\omega,\omega^2$. For pair $i,j$ the server
uses the constant component of $t(r_i+tv_i)(r_j+tv_j)$ as coefficient.
Since $\sum t=\sum t^2=0$ and $\sum t^3=3$, the three sums recover
three times the record. Three is a unit in both rings. The binary
version treats records as bit strings. It uses less communication and
server time here, but requires XOR access to the representation. The integer
scheme is relevant when the server must use the specified group law.
These measurements compare elementary implementations. They give no
runtime comparison with Li's asymptotic construction.

\appendix
\section{Formal verification}\label{app:formal}
The \href{\src/checks}{accompanying Lean 4 source} imports Mathlib and
uses the namespace \texttt{OneReply}. It uses finite sums, the rings
$\mathrm{Fin}\ 2$ and $\mathrm{Fin}\ 3$, products of finite types,
permutations and integer scalar multiplication on additive commutative
groups. The finite table checks use kernel reduction. No result of
Su or Li is imported into Lean.

\begin{itemize}
\item \texttt{cancel}, \texttt{unit\_table}, \texttt{shift\_commutes}
and \texttt{small} check the identities and coefficient bound.
Given the permutations and joint zero condition in \texttt{Masks},
\texttt{query} constructs an equivalence. For finite description
spaces \texttt{uniform\_slot} and \texttt{privacy} give equality of
sums of every natural-valued statistic. The former compares with a
uniform seed and the latter compares any two targets.
\item \texttt{sign\_unit}, \texttt{row} and \texttt{retrieval} check
the sign, the integer vector identity and recovery for a finite index
type and any additive commutative group. \texttt{zero\_mean} proves the
expectation argument for a uniform finite seed, deterministic queries
in the seed type and equality of all integer-valued marginal sums.
\item \texttt{grid} implements the rectangle. \texttt{tensor\_eval},
\texttt{triangular}, \texttt{mask\_eval}, \texttt{trit\_eval} and
\texttt{fromControls} implement the construction given finite
generator lists with coefficient vectors evaluating to the constant
and the separating bit-valued tests.
\texttt{seed\_card} computes the number of seeds.
\texttt{corruption} bounds the number of seeds hitting a marked position
by the total number of marks across the three tables.
\end{itemize}
The subset tests, asymptotics, distance argument, random ordering of
the reads and passage from counts to probabilities are proved in the
text. The software tests and timing measurements are separate from the
formalization. The checked declarations depend only on the standard
axioms of propositional extensionality, classical choice and quotient
soundness.

\end{document}